\documentclass[11pt]{amsart}
\newcommand{\paperauthor}{Kish.}
\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{amssymb,amsmath,amsthm}
\usepackage{enumitem}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={No three-piece dissection of a regular hexagon into a square with simple polygonal pieces and at most eight reflex corners},pdfauthor={Kish.}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem*{maintheorem}{Main Theorem}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\R}{\mathbb{R}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\Q}{\mathbb{Q}}
\DeclareMathOperator{\interior}{int}
\DeclareMathOperator{\cl}{cl}
\newcommand{\Fl}{\mathbb{F}}
\newcommand{\codeurl}{\url{https://github.com/kishworlds/hex2square}}

\title[Three-piece hexagon-to-square dissections]{No three-piece dissection of a regular hexagon into a square with simple polygonal pieces and at most eight reflex corners}
\author{\paperauthor}
\date{December 2, 2026}

\begin{document}

\begin{abstract}
For the classical problem of cutting a regular $n$-gon into as few pieces as possible that can be
rearranged into a square, Sloane and Theobald write that ``it seems to be difficult to obtain
nontrivial lower bounds''; for the regular hexagon the best construction has five pieces. We prove a restricted lower bound for three
pieces: a regular hexagon cannot be cut into three simple polygons that can be rearranged by
isometries, reflections allowed, into a square, if the three polygons have \emph{at most eight
reflex corners in total}. Assuming the two-piece theorem of our earlier paper (which is formally
verified in Lean), the same holds for pieces that have connected interior but may have holes or
pinch points, because such pieces must then be simple polygons. The proof classifies the cut graph of
a split into three simple polygons into six topologies, enumerates for each number $k\le 8$ of reflex
corners all combinatorial types and all ways of matching the pieces ($28\,246\,352$ matchings at
$k=8$), and decides the linear system for the corner angles of every matching with exact rational
certificates. The matchings that this leaves are excluded by hand ($k\le1$), by exact filters on chord
angles and side lengths, and, for the last $169$ (at $k=3,\dots,8$), twice: by exact length certificates over
the field $\Q(\sqrt2,r)$ with $r^4=3$, and by three arguments that hold for every $k$: a field-theoretic area argument
(not all corner angles can be rational in degrees), a chain of congruent corners that ends in a
$120^\circ$ star which does not fit in the square, and a positivity argument for the lengths of
glued segments. The result is computer-assisted. Only its last step is formally verified: Lean~4 checks
that none of the $169$ matchings is realised, assuming the list of the $169$ and the facts that a dissection
realising a matching provides; the enumeration and the passage from a dissection to its matching are not
formalized. The general three-piece question (more reflex corners, pieces with disconnected interior)
remains open.
\end{abstract}

\maketitle

\section{Introduction}

Let $s(n)$ be the least number of pieces into which a regular $n$-gon can be cut so that the pieces
can be rearranged into a square of the same area. Sloane and Theobald \cite{ST} survey this problem
and its rectangle version $r(n)$; for both, ``the pieces may be turned over and the cuts must be
simple curves''. They record the best known upper bounds (OEIS A110312 for $s(n)$ and A362939 for
$r(n)$, \cite[Remark~1.8]{ST}), among them $s(6)\le5$ for the regular hexagon (Busschop's five-piece
dissection of 1873, see \cite{OEIS}; it is listed in the table \cite[Fig.~1]{KKU}, which refers to
\cite[p.~118]{Fr}), and write that ``it seems to be difficult to obtain nontrivial
lower bounds on any of $s(n)$, $r(n)$, or $q(n)$'' \cite[Remark~1.7]{ST} (there $q(n)$ is the least number of
pieces for a monotile, a shape that tiles the plane). The same remark notes that
lower bounds are known for more restricted classes of dissections (only polygonal cuts, or ``glass
cuts''). For instance, Kranakis, Krizanc and Urrutia prove $\lceil n/4\rceil\le p(n,4)$ for the least
number $p(n,4)$ of pieces in a dissection of a regular $n$-gon into a square by polygonal cuts, for all
sufficiently large $n$ \cite[Theorem~3]{KKU} (for $n=6$ it would give at most $2$). Demaine, Kamata and
Uehara \cite{DKU} proved that the equilateral triangle needs four polygonal pieces to form a square if they are \emph{not
turned over}; whether three suffice when they may be turned over is left open there. In an earlier paper \cite{K} we
proved that a regular hexagon has no two-piece dissection into any rectangle, for polygonal pieces,
which gives $r(6)=3$ for such pieces; that theorem is formally verified in Lean~4. Since a square is a
rectangle, it also gives $s(6)\ge3$ for polygonal pieces.

This paper is about three pieces and the square. A three-piece dissection of the hexagon into
\emph{some} rectangle exists \cite[Fig.~3]{ST}, so any proof that three pieces cannot form a square has
to use the shape of the square, not only its angles. We do not settle the three-piece question; we
settle it for pieces with few reflex corners.

\begin{maintheorem}
\begin{enumerate}[label=(\roman*)]
\item There is no dissection of a regular hexagon into three pieces that can be rearranged by
  isometries (reflections allowed) into a square, if all three pieces are simple polygons and they
  have at most eight reflex corners in total.
\item Assume the main theorem of \cite{K} (no two-piece dissection of a regular hexagon into a
  rectangle, for pieces that are compact, the closure of their interior, with boundary a finite union
  of segments; no connectivity assumed). Then in every three-piece dissection of a regular hexagon
  into a square whose pieces are of this kind and have \emph{connected interior} (holes and pinch
  points allowed), all three pieces are simple polygons. Hence, by (i), they have at least nine reflex
  corners in total.
\end{enumerate}
\end{maintheorem}

A \emph{reflex corner} of a simple polygon is a corner with interior angle in $(180^\circ,360^\circ)$.
For $k=0$ the pieces are convex, and the case of convex pieces is the first step (Theorem~\ref{thm:A}).
Dissections into fewer than three pieces are excluded by \cite{K}; see Remark~\ref{rem:fewer}.

\emph{What is not claimed.} We do not prove $s(6)\ge4$, not even for polygonal pieces. Open are:
simple pieces with nine or more reflex corners in total; pieces whose interior is disconnected (for
example a ``bow-tie'' made of two parts that touch at one point); and four pieces. Section~\ref{sec:open}
says what is known about these.

\subsection*{Outline}
Section~\ref{sec:setting} fixes the setting. Section~\ref{sec:fit} proves three facts about how much of
the hexagon fits into the square, among them that no point of the square is the centre of a
$120^\circ$ star with three arms of length equal to the side of the hexagon (Lemma~\ref{lem:E}).
Section~\ref{sec:cut} shows that the cut graph of a split of a convex polygon into three simple
polygons is one of six multigraphs, and that every reflex corner sits at a bend of the cut or at a
junction of three pieces (Lemma~\ref{lem:cut}). For a fixed number $k$ of reflex corners there are
therefore finitely many combinatorial \emph{types} of splits, and finitely many ways to match the
pieces of a split of the hexagon with those of a split of the square. Section~\ref{sec:types} sets up
a linear system for the corner angles of a matching, and Section~\ref{sec:filters} three exact filters.
Section~\ref{sec:comp} gives the results for $k=0,\dots,8$: for $k\le2$ everything is excluded by the
computation and a few short arguments by hand; for $k=3,\dots,8$, $169$ matchings survive the angle
system and the first two filters. Section~\ref{sec:general} proves three statements valid for every $k$
(Theorem~\ref{thm:psi}, Lemma~\ref{lem:E3}, Lemma~\ref{lem:LT}), and Section~\ref{sec:main} shows that
they exclude all $169$ survivors; the third filter excludes them as well, independently. Section~\ref{sec:H}
proves (ii). Section~\ref{sec:verify} describes the programs, the exact checks and the independent
re-enumeration, and lists what was not done. Section~\ref{sec:lean} describes the Lean formalization of the
last step.

\medskip\noindent\emph{How this proof was found.} The argument, the programs, the Lean code and most of the
text were produced by the AI system Claude (Anthropic), working under the author's direction. The proofs and
the computations were checked by separate AI review passes, which also wrote their own programs for the
enumeration and for the final tests (Section~\ref{sec:verify}). No human mathematician has reviewed this
paper.

\section{Setting}\label{sec:setting}

Throughout, $S=[0,1]^2$ is the unit square with corners $W_0=(0,0)$, $W_1=(1,0)$, $W_2=(1,1)$,
$W_3=(0,1)$, and $H$ is the regular hexagon of the same area, with side
\[
a=\sqrt{2/(3\sqrt3)}\approx0.62040,\qquad a^2=\tfrac{2\sqrt3}{9},
\]
corners $V_k=a(\cos60k^\circ,\sin60k^\circ)$ ($k\in\Z/6$) and sides $E_k=V_kV_{k+1}$; the sides of $S$
are $E_k=W_kW_{k+1}$ (the same letters name the sides of $H$ and of $S$; the context always says which
is meant). The short diagonal of $H$ is $\sqrt3a\approx1.07457$ and its diameter is
$2a\approx1.24081$. Every dissection of a regular hexagon into a square is similar to one of $H$ into
$S$. Angles are in degrees.

\begin{definition}
An \emph{$m$-piece dissection of $H$ into $S$} consists of compact sets $P_1,\dots,P_m\subset\R^2$, each
the closure of its interior and with boundary a finite union of segments, with $H=\bigcup P_i$ and
pairwise disjoint interiors, and isometries $g_i$ (reflections allowed) with $S=\bigcup g_i(P_i)$, again
with pairwise disjoint interiors. A \emph{simple polygon} is a closed topological disk with polygonal
boundary.
\end{definition}

\begin{remark}\label{rem:fewer}
If compact pieces with empty interior were allowed, they could be discarded: if $P_3$ has empty
interior, $H\setminus P_3$ is dense in $H$ and contained in the closed set $P_1\cup P_2$, so
$H=P_1\cup P_2$, and likewise in $S$. Two pieces are excluded by the main theorem of \cite{K} (a square
is a rectangle), and one piece because $H$ is not congruent to $S$. Simple polygons have non-empty
interior.
\end{remark}

The following lemma is used in Sections~\ref{sec:general} and~\ref{sec:H}.

\begin{lemma}\label{lem:P}
Let $X\subset\R^2$ be compact, equal to the closure of its interior, with $\partial X$ contained in a
finite union of segments, and let $\ell_1,\dots,\ell_N$ be the lines containing these segments. Then $X$
is the union of the closures of those open convex cells of the arrangement $\R^2\setminus\bigcup\ell_i$
that lie in $\interior X$. In particular $X$ is a finite union of bounded convex polygons with non-empty
interior, each an intersection of finitely many closed half-planes.
\end{lemma}

\begin{proof}
Each open cell is connected and disjoint from $\partial X$, so it lies in $\interior X$ or in
$\R^2\setminus X$. The set $\interior X\setminus\bigcup\ell_i$ is dense in $\interior X$, so
$X=\cl(\interior X)$ is contained in the union of the closures of the cells lying in $\interior X$;
conversely each such closure lies in $X$. The closure of a cell is the intersection of the corresponding
closed half-planes; it is bounded since it lies in $X$, and it has non-empty interior.
\end{proof}

\section{What fits into the square}\label{sec:fit}

For a set $Y$ and a direction $\varphi$ let $w_\varphi(Y)$ be the width of $Y$ in direction $\varphi$.
If $Y$ lies in a unit square whose sides have directions $\varphi$ and $\varphi+90^\circ$, then
$w_\varphi(Y),w_{\varphi+90^\circ}(Y)\le1$. For $p,q\in Y$, $w_\varphi(Y)\ge|pq|\,|\cos(\varphi-\psi)|$
where $\psi$ is the direction of $pq$. Note
\begin{equation}\label{eq:cos15}
(\sqrt3a\cos15^\circ)^2=\frac{2}{\sqrt3}\cdot\frac{2+\sqrt3}{4}=\frac{2+\sqrt3}{2\sqrt3}>1
\iff 2>\sqrt3 .
\end{equation}

\begin{lemma}[Fitting in $H$]\label{lem:fitH}
Let $P\subset H$ and let $g$ be an isometry with $g(P)\subset S$. Then $P$ contains neither four corners
of $H$ nor the three corners $V_i,V_{i+2},V_{i+4}$.
\end{lemma}

\begin{proof}
Let $X\subset P$ be a set of corners of $H$; since $S$ is convex, $g(\operatorname{conv}X)\subset S$. It
suffices to find, for every direction $\varphi$, two points $p,q\in X$ with $|pq|\ge\sqrt3a$ whose
direction lies within $15^\circ$ (mod $180^\circ$) of $\varphi$ or of $\varphi+90^\circ$; then
$\max(w_\varphi,w_{\varphi+90^\circ})\ge\sqrt3a\cos15^\circ>1$ by \eqref{eq:cos15}. Directions are
taken mod $180^\circ$; $V_k-V_j$ has direction $90^\circ+30^\circ(j+k)$ and length
$a\,|2\sin(30^\circ(k-j))|$. For $X=\{V_0,V_2,V_4\}$ the three edges have length $\sqrt3a$ and
directions $150^\circ,90^\circ,30^\circ$; adding $90^\circ$ gives $60^\circ,0^\circ,120^\circ$, so all six
multiples of $30^\circ$ occur. For $X=\{V_0,V_1,V_2,V_3\}$: $V_0V_2$ ($150^\circ$) and $V_1V_3$ ($30^\circ$)
have length $\sqrt3a$, $V_0V_3$ ($0^\circ$) has length $2a$; adding $90^\circ$ again gives all six. For
$X=\{V_0,V_1,V_3,V_4\}$: $V_0V_3$ ($0^\circ$), $V_1V_4$ ($60^\circ$) of length $2a$ and $V_0V_4$, $V_1V_3$
($30^\circ$) of length $\sqrt3a$; again all six. Every other set of four corners is congruent under a
symmetry of $H$ to one of $\{0,1,2,3\}$, $\{0,1,3,4\}$, $\{0,1,2,4\}\supset\{0,2,4\}$, and larger sets
contain four corners.
\end{proof}

\begin{lemma}[Fitting in $S$]\label{lem:fitS}
Let $P\subset H$ and let $g$ be an isometry with $g(P)\subset S$. Then $g(P)$ does not contain two
opposite corners of $S$.
\end{lemma}

\begin{proof}
Opposite corners of $S$ are $\sqrt2$ apart, while $H$ has diameter $2a$ and $(2a)^2=8/(3\sqrt3)<2$.
\end{proof}

\begin{lemma}[$120^\circ$ star]\label{lem:E}
There is no point $z\in S$ with three rays from $z$ at mutual angles $120^\circ$, each containing a point
of $S$ at distance at least $a$ from $z$.
\end{lemma}

\begin{proof}
Let the rays contain $X_1,X_2,X_3\in S$ with $|zX_i|\ge a$. By convexity the points $Y_i$ of the segments
$zX_i$ at distance $a$ from $z$ lie in $S$. $Y_1Y_2Y_3$ is an equilateral triangle of side $\sqrt3a$,
whose side directions, together with these directions plus $90^\circ$, are six directions $30^\circ$
apart. As in Lemma~\ref{lem:fitH}, its width in one of the two coordinate directions is at least
$\sqrt3a\cos15^\circ>1$.
\end{proof}

(Equivalently: the largest equilateral triangle in a unit square has side $\sec15^\circ\approx1.035<\sqrt3a$.)

\section{The cut graph of a split into three simple polygons}\label{sec:cut}

Let $K\in\{H,S\}$ be the union of three simple polygons $A,B,C$ with pairwise disjoint interiors (a
\emph{split} of $K$). The \emph{cut graph} $G$ is the closure of $(\partial A\cup\partial B\cup\partial
C)\cap\interior K$. It is a finite plane graph whose vertices are its points on $\partial K$
(\emph{attachments}), the interior points where three pieces meet (\emph{junctions}), and the interior
points where exactly two pieces meet and both have a corner (\emph{bends}). A corner of $K$ that is not an
attachment is an \emph{uncut corner}; exactly one piece contains it, with the full angle of $K$. The
\emph{nodes} of the split are the corners of $K$ and the vertices of $G$.

\begin{lemma}\label{lem:cut}
\begin{enumerate}[label=(\alph*)]
\item Every interior vertex of $G$ has degree $2$ (a bend) or $3$ (a junction), and every attachment
  carries $1$ or $2$ cut edges.
\item $G\cup\partial K$ is connected, every edge of $G$ has two different pieces on its two sides, and
  there are $b\ge2$ attachments.
\item With $j$ junctions and $d_i$ cut edges at the $i$-th attachment, $j=4-\sum d_i$.
\item With bends suppressed, $G$ has no loops and is one of six multigraphs: two disjoint chords
  (\emph{I}); two chords sharing an attachment (\emph{Iv}); a \emph{lens} (two edges with the same two
  attachments); a \emph{tripod} (one junction joined to three attachments); a tripod with two legs at
  one attachment (\emph{Dp}); two junctions joined by two edges, each with one leg to $\partial K$
  (\emph{D}; one piece is enclosed).
\item At a bend exactly one of the two pieces has a reflex corner. At a junction at most one piece has
  a reflex corner (an \emph{R-junction}); otherwise all three angles are less than $180^\circ$ (a
  \emph{Y-junction}), or one piece passes straight through it and the other two angles sum to
  $180^\circ$ (a \emph{T-junction}). No reflex corner lies on $\partial K$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) A simple polygon has a single sector at each of its boundary points. Around an interior point the
sectors of the pieces present alternate with the edges of $G$, so the degree is the number of pieces
present ($2$ or $3$). At a point of $\partial K$ the sectors fill the germ of $K$ and are separated by
cut edges, so there are (number of pieces present) $-1\in\{1,2\}$ of them.

(b) Let $\Gamma$ be a component of $G$ that does not meet $\partial K$, let $U$ be the unbounded
component of $\R^2\setminus\Gamma$ and $\gamma\in\Gamma\cap\partial U$. The other components of
$G\cup\partial K$ are compact and disjoint from $\Gamma$, so points of $U$ near $\gamma$ lie in
$\interior K\setminus G$, i.e.\ in the interior of some piece; some piece $X$ has interior points of $U$
arbitrarily close to $\gamma$, so $\gamma\in X$, and $\gamma\in\partial X$ since $\gamma$ is on the
boundary of some piece $Y$ whose interior would otherwise meet $\interior X$. The simple closed curve
$\partial X$ is connected and lies in $G\cup\partial K$, so $\partial X\subset\Gamma$. Then $U$ is
connected, unbounded and disjoint from $\partial X$, so it lies in $\R^2\setminus X$, contradicting
$\interior X\cap U\ne\emptyset$. Hence every component of $G$ meets $\partial K$. A point in the relative
interior of an edge lies in exactly two pieces with half-disk germs; if both belonged to one piece the
point would be interior to it. A point of $\partial K$ that is not an attachment lies in exactly one
piece, which is constant along each open arc of $\partial K$ between consecutive attachments; at an
attachment the two sectors next to $\partial K$ are separated by a cut edge and so belong to different
pieces. If $b=0$ then $G=\emptyset$ by connectedness and $K$ is one piece; if $b=1$ the single arc would
carry one piece on both sides of the attachment. So $b\ge2$.

(c) Each piece is one face of $G\cup\partial K$, so there are $F=4$ faces. With $\beta$ bends and $E_c$
cut edges (bends suppressed), $V=b+j+\beta$ and $E=b+E_c+\beta$ (uncut corners of $K$ add one vertex and
one edge each). Euler's formula gives $E_c=j+2$, and counting edge ends $2E_c=3j+\sum d_i$.

(d) A loop at a junction $v$ uses two of its three ends, and (bends suppressed) it has no vertex other
than $v$; so it meets the rest of $G\cup\partial K$ only at $v$, and it lies in $\interior K$. If the
third edge at $v$ started inside the loop, everything reached through it would stay inside the closed
disk bounded by the loop, which lies in $\interior K$, so the component of $v$ would miss $\partial K$,
against (b); so it goes outside and is a bridge of $G\cup\partial K$, with the same face on both sides,
against (b). A loop $\ell$ at an attachment $p$ uses both ends at $p$;
following $\ell$ closely on its outer side joins the sector at $p$ between $\partial K$ and the first end
of $\ell$ to the sector between the second end and $\partial K$ without crossing $G$, so one piece has two
sectors at $p$, against (a). By (a)--(c), $d_i\in\{1,2\}$, $b\ge2$, $\sum d_i\le4$, so $j\le2$ and the
multiset $(d_i)$ is $(1,1)$ with $j=2$; $(1,1,1)$ or $(2,1)$ with $j=1$; or $(1,1,1,1)$, $(2,1,1)$, $(2,2)$
with $j=0$. In each case $E_c=j+2$, no loops and connectedness leave exactly one multigraph. For
$(1,1)$, $j=2$, there are $4$ edges: an edge joining the two attachments would leave the two junctions
with two ends each among themselves, i.e.\ a $\theta$-graph on them or a loop, in a component missing
$\partial K$; both attachments on one junction leave a loop at the other; so each junction has one leg
and the two are joined by two edges: D. For $(1,1,1)$, $j=1$: the tripod, or an edge between two
attachments and a loop at the junction. For $(2,1)$, $j=1$: Dp, or an edge between the two attachments
and a loop. For $j=0$ every edge joins two attachments: $(1,1,1,1)$ gives I (two chords cannot cross,
since a crossing would be an interior vertex of degree $4$), $(2,1,1)$ gives Iv or a loop at the double
attachment, and $(2,2)$ gives the lens or two loops. Without loops this leaves D, tripod, Dp, I, Iv,
lens.

(e) At a bend the two angles sum to $360^\circ$ and differ from $180^\circ$. At a junction the three angles
sum to $360^\circ$. At an attachment the angles of the pieces present sum to $180^\circ$ or to the angle of
$K$, and an uncut corner has the angle of $K$.
\end{proof}

\begin{corollary}\label{cor:k}
The total number $k$ of reflex corners of the three pieces equals the number of bends plus the number of
R-junctions, in the split of $H$ and also in the split of $S$. A lens, a Dp and a D need at least one
bend.
\end{corollary}

\begin{proof}
The first statement is Lemma~\ref{lem:cut}(e); congruent pieces have the same reflex corners. In a lens,
Dp or D two edges have the same two ends, and without a bend they would be the same segment.
\end{proof}

\section{Types, matchings and the angle system}\label{sec:types}

\subsection{Types}
A \emph{type} of a split of $K\in\{H,S\}$ with $k$ reflex corners records: one of the six topologies of
Lemma~\ref{lem:cut}(d); the position of each attachment, at a corner of $K$ (at most one per corner) or in
the open interior of a side (any number per side, in order along the side); the number of bends on each
edge of $G$; for each bend, which of its two pieces is reflex there; and for each junction its kind (Y; T
with a chosen straight piece; or R with a chosen reflex piece), with $\#\text{bends}+\#\text{R-junctions}=k$.
From these data each piece is written as a cyclic list of corners, each labelled as an uncut corner of
$K$, an attachment, a junction or a bend, with its reflex flag, together with its edges (on a side of $K$,
or cut); a piece passing straight through a T-junction has no corner there. By Lemma~\ref{lem:cut} and
Corollary~\ref{cor:k}, every split into three simple polygons with $k$ reflex corners has one of these
types.

Some types are dropped because no real split has them: an edge without bends joining two points of one
closed side of $K$ (it would lie in $\partial K$); two edges without bends with the same two ends (lens;
the two edges of Dp from the double attachment to the junction; the two edges of D between the junctions);
a T-junction whose straight bar has no bends and both ends on one closed side; a piece with fewer than
three corners; a convex piece with two edges on one side of $K$. Each exclusion is a fact about every real split, so
no type that occurs in a dissection is lost. The \emph{fitting
filters} drop the $H$-types in which a piece contains four corners of $H$ or three corners
$V_i,V_{i+2},V_{i+4}$ (Lemma~\ref{lem:fitH}), and the $S$-types in which a piece contains two opposite
corners of $S$ (Lemma~\ref{lem:fitS}). (A piece that contains a corner of $K$ has a corner there, so this
is read off the corner lists.)

\emph{Symmetry reduction.} If $(P_i,g_i)$ is a dissection whose splits have types $T_H$ and $T_S$, and
$\varphi$ is a symmetry of $H$ and $\psi$ one of $S$, then $(\varphi P_i,\psi\circ g_i\circ\varphi^{-1})$ is
a dissection with types $\varphi(T_H)$ and $\psi(T_S)$. So it suffices to use one representative of each
orbit of $H$-types under $D_6$ and of $S$-types under $D_4$. Representatives are chosen by a canonical key
that records every piece of the image of the type under each symmetry (corners, edges and reflex flags,
attachments by their slot and order after the symmetry, interior nodes renamed in order of first
appearance) and takes the minimum. Equal keys mean that one type is the image of the other: the key of
an image lists all its pieces with their labelled corners, their edges and their flags, and the
attachments by slot and order, and the type is recovered from its pieces (the cut graph is the union of
their cut edges, and the bends, junction kinds and reflex flags are read off the corner labels); so two
images with the same key are the same type up to renaming interior nodes. The reduction is also covered
by the runs without symmetry reduction at $k\le3$ and by the independent enumeration at every $k\le8$
(Section~\ref{sec:verify}).

\subsection{Matchings}
A \emph{matching} of an $H$-type and an $S$-type is a bijection between their pieces that pairs pieces
with the same number of corners and of reflex corners, together with a cyclic alignment of the corners of
each pair, possibly reversed (a reflection), that sends reflex corners to reflex corners. A dissection
\emph{realises} the matching if its splits have these types and each $g_i$ maps the corners of the piece
$P_i$ as the alignment says. Congruent polygons have equal angles and side lengths at corresponding
corners, in cyclic order up to reversal; so every dissection into three simple polygons with $k$ reflex
corners realises, up to the symmetries above, a matching of two representative types with $k$ reflex
corners.

\subsection{The angle system}\label{ssec:angle}
The unknowns are the interior angles $x_c$ of the pieces at their corners; aligned corners of an
$H$-piece and of its $S$-piece share one unknown. The conditions, imposed in both splits, are:
\begin{enumerate}[label=(\arabic*)]
\item \emph{node sums}: at a corner of $K$ the angles there sum to $120$ ($H$) or $90$ ($S$); at an
  attachment in an open side to $180$; at a bend and at a Y- or R-junction to $360$; at a T-junction
  the two pieces other than the straight one sum to $180$;
\item \emph{piece sums}: a piece with $n$ corners has angle sum $(n-2)180$;
\item \emph{turning}, for convex pieces only: if a convex piece has edges on sides $E_i$ and $E_j$ of $K$
  that are consecutive among its edges on $\partial K$ (counter-clockwise), the sum of $180-x_c$ over its
  corners between them equals $(\beta_j-\beta_i)\bmod360\in(0,360)$, where $\beta_i$ is the direction of
  $E_i$;
\item \emph{bounds}: $0<x_c<180$ at convex corners, $180<x_c<360$ at reflex corners.
\end{enumerate}
Every condition holds in every realisation. For (1), (2) this is clear. For (3): a convex piece inside
$K$ traverses its edges on $\partial K$ in the direction of $\partial K$, and the turning of a convex polygon
between two of its edges lies in $(0,360)$. For (4): every piece has non-empty interior, so every angle is
positive; at an attachment in an open side the pieces present (at least two) have angles summing to
$180$, so none has $180$; at a corner of $K$ they sum to $120$ or $90$; at a Y-junction all are below
$180$ by definition; and the straight piece of a T-junction is not given a corner. Conversely every corner
of a piece is recorded, since the boundary of a piece consists of parts of $\partial K$ and of $G$.
Nothing is assumed about the turning of a non-convex piece; dropping that condition only weakens the
system.

\subsection{Decisions and certificates}\label{ssec:cert}
Each matching gets one of four verdicts.
\begin{itemize}
\item \emph{Clash}: an uncut corner of $H$ ($120^\circ$) is aligned with an uncut corner of $S$
  ($90^\circ$).
\item \emph{Farkas}: a rational vector $y$ such that, writing the system as $Ax=b$ with the closed box
  $L\le x\le U$, $\max_{L\le x\le U}(y^{\top}A)x<y^{\top}b$ or $\min>y^{\top}b$; then there
  is no solution even with closed bounds.
\item \emph{Degenerate}: a rational $y$ certifying, by weak LP duality, that $x_i\le L_i$ or $x_i\ge U_i$
  on the closed feasible set for some coordinate $i$; then there is no solution with strict bounds.
\item \emph{Open}: none of these was found (the strict system is feasible in floating point).
\end{itemize}
Floating-point linear programming (HiGHS) only proposes certificates; a certificate is accepted after
an exact check in rational arithmetic, and a separate checker program re-enumerates the types and
matchings and re-checks every certificate in rational arithmetic, without any floating-point library.

\section{Three exact filters}\label{sec:filters}

The open matchings are passed through three further tests. Each uses only facts that hold in every
realisation, so a kill is a proof that the matching has no realisation.

\subsection*{(A) Chord angles}
Let a piece have consecutive corners $V$ (a corner of $K$) and $P$ (an attachment in an open side $E_s$
that does not contain $V$), so that the side $VP$ is a straight cut, and assume that the other side of the
piece at $P$ lies on $E_s$, running towards its end $X$. (This hypothesis is needed and is checked by the
program; it fails for the middle piece at an attachment that carries two cut edges, and such a corner
gets no bound.) Then the angle of the piece at $P$ is $\angle XPV$. As $P$ runs
over the open side, the direction from $P$ to $V$ turns monotonically, so $\angle XPV$ lies strictly
between its limits at the two ends of $E_s$. Writing $Y$ for the other end of $E_s$, the limit at $Y$ is the
angle $\angle XYV$ of the triangle $VYX$, and the limit at $X$ is $180^\circ-\angle YXV$, the supplement of an
angle of that triangle. The triangle is inscribed in the circumcircle of $K$, so by the inscribed angle
theorem both limits are multiples of $30^\circ$ ($H$) or $45^\circ$ ($S$). The filter adds these open bounds to the angle system and decides again with exact certificates. An
example: for $V=V_i$ and $P$ in the open side $E_{i+3}$, $\angle V_{i+4}PV_i$ lies strictly between
$60^\circ$ and $90^\circ$; so the segment from $V_i$ cannot meet that side at a right angle. (The bounds
computed by the program were compared with the inscribed-angle values in rational arithmetic for all $48$
configurations in $H$ and $16$ in $S$.)

\subsection*{(B) Side lengths}
A side of an $H$-piece and the side of its $S$-piece aligned with it have the same length, and two sides of
pieces with the same two end nodes in one split are the same segment. This gives classes of sides of equal
length. A side whose two ends are on $\partial K$ has a known range: between two corners of $K$ it is
$a$, $\sqrt3a$, $2a$ or $1$ (a side joining opposite corners of $S$, of length $\sqrt2$, is excluded by the
fitting filter, which the angle run applies at every $k\ge1$; the separate program for $k=0$ ran without
that filter on the $S$ side, but filter (B) is not used at $k=0$); from a corner along a side to an
attachment it is in $(0,a)$ or $(0,1)$; from a corner to an attachment in a side not containing it,
strictly between the distances to the ends of that side (the distance is monotone there, because the
foot of the perpendicular from the corner to the line of the side is an end of the side or lies outside
it); between attachments in two open sides, between the distance of the
two closed sides and the largest distance of their ends. A class containing two sides with disjoint ranges
is a contradiction. Squared lengths are of the form $pa^2$ or $q$ with $p,q\in\Q$, and are compared
exactly. For instance, a side between points of two opposite open sides of $H$ has length in
$[\sqrt3a,2a]$, while a side between two corners of $S$ has length $1<\sqrt3a$.

\subsection*{(C) Lengths with directions}
This filter fixes angles first: an angle is \emph{fixed} to $v$ if both bounds $x_c\le v$ and $x_c\ge v$
follow, by rational certificates checked exactly, from the angle system with the closed bounds and the
chord bounds of (A). In each split, directions are propagated along a piece through corners with fixed
angles that are multiples of $15^\circ$; sides on $\partial K$ have known directions, and two sides with the
same end nodes have opposite directions. Then it writes linear equations for the unknown positions of the
nodes, the lengths of the sides, and the distances to nodes passed straight: positions along sides of known
direction, closure of a piece all of whose sides have known relative directions, equal lengths of aligned
sides, and $L=L_1+L_2$ for a side through a T-junction. The coefficients lie in
$\Fl=\Q(\sqrt2,r)$ with $r=3^{1/4}$ ($\sqrt3=r^2$, $a=\sqrt2\,r/3$, and $\cos,\sin$ of multiples of
$15^\circ$ lie in $\Fl$); since $[\Fl:\Q]=8$, elements are stored by eight rational coordinates and zero
tests are exact. A matching is killed if the equations are inconsistent (\emph{C:eq}, certificate
$\lambda$ with $\lambda^{\top}M=0$, $\lambda^{\top}c\ne0$), if a quantity that must be positive is
determined to be non-positive (C:ineq; never used below), or if three sides leave one node of $S$ along
rays at mutual $120^\circ$, each with length determined to be at least $a$ (\emph{E:star}; impossible by
Lemma~\ref{lem:E}). The checker re-checks every fixed-angle certificate and every linear combination
exactly.

\section{The computation for \texorpdfstring{$k=0,\dots,8$}{k = 0,...,8}}\label{sec:comp}

\subsection{\texorpdfstring{$k=0$}{k = 0}: convex pieces}

\begin{theorem}\label{thm:A}
There is no three-piece dissection of $H$ into $S$ into convex pieces.
\end{theorem}

Convex pieces with non-empty interior are simple polygons with no reflex corner, so by
Lemma~\ref{lem:cut} and Corollary~\ref{cor:k} the splits are of type I, Iv, or a tripod with a Y- or
T-junction. This case was run with a separate program written for convex pieces (and without the
fitting filter on the $S$ side): $75$ representative $H$-types and $72$ $S$-types, $179\,680$ matchings,
of which $179\,642$ have a Farkas certificate, $22$ a degeneracy certificate, and $16$ are open; the $16$
belong to three pairs of types. Runs without symmetry reduction on the $S$ side ($1\,013\,632$
matchings) and on the $H$ side ($1\,731\,936$) leave exactly the images of these three pairs. Every
certificate was checked in rational arithmetic. The three pairs are excluded by hand.

\emph{Pair 1.} $H$: a T-tripod with ends $V_0,V_2,V_4$ whose straight piece is the triangle $V_0V_1V_2$;
$S$: a Y-tripod with ends at two adjacent corners and one point of the opposite side. Each split has one
triangle, so the triangles are matched; the one in $S$ has a whole side of $S$ (length $1$) as an edge, the
one in $H$ has edges $a,a,\sqrt3a$, and $a^2\ne1\ne3a^2$.

\emph{Pair 2.} $H$: a T-tripod with ends $V_0,V_2$ and $P$ inside $E_3$, straight along $V_0P$, with a stem
from $V_2$; the piece $PV_4V_5V_0$ has angles $\alpha,120,120,\beta$ with $\alpha+\beta=120$. $S$: a
Y-tripod with ends at one corner and inside the two sides not touching it; every $S$-piece has a corner of
$90^\circ$. So $\alpha=90$ or $\beta=90$. If $\alpha=90$, $P$ is the foot of the perpendicular from $V_0$
to the line of $E_3$, which is $V_4$; if $\beta=90$, the cut leaves $V_0$ along $V_0V_2$ and meets
$\partial H$ at $V_2$. Both contradict $P\in E_3$ open.

\emph{Pair 3.} $H$: a T-tripod with ends $V_0$, $P_1$ inside $E_1$ and $P_2$ inside $E_4$, straight along
$P_1P_2$, which cuts off the pentagon $P_1V_2V_3V_4P_2$; $S$: a Y-tripod with ends inside three sides, one
piece a pentagon with two adjacent corners of $S$. The pentagons are matched; the one in $S$ has two
$90^\circ$ angles and the one in $H$ has angles $\gamma_1,120,120,120,\gamma_2$, so $\gamma_1=\gamma_2=90$
and $P_1P_2$ is perpendicular to $E_1$, of length $\sqrt3a$. In both pentagons exactly one edge joins the two
right angles: $P_1P_2$ and a side of $S$. So $\sqrt3a=1$, i.e.\ $2/\sqrt3=1$. False.

\begin{remark}
For the rectangle with sides $\sqrt3a$ and $\tfrac32a$ (area $1$) instead of the square, the configuration
of Pair~3 gives no contradiction, and it is a real three-piece dissection. This is where the shape of the
square, not only its angles, enters.
\end{remark}

\subsection{\texorpdfstring{$k\ge1$}{k >= 1}: the angle run}
For $k\ge1$ one program enumerates the types with $k$ reflex corners, applies the exclusions and the
fitting filters of Section~\ref{sec:types}, reduces by symmetry and decides all matchings of all pairs of
representatives. Table~\ref{tab:run} gives the results. At $k=1$ a separate, earlier program (written for
exactly one reflex corner) gives $364\times153$ representatives (some duplicated by the naming of the two
junctions of a D-type), $196\,912$ matchings, $196\,908$ Farkas, $2$ degenerate and $2$ open, on the same
single pair of types as the general program.

\begin{table}[ht]
\small
\setlength{\tabcolsep}{2.8pt}
\begin{tabular}{r r r r r r r r r}
$k$ & $H$-types & $S$-types & matchings & clash & Farkas & degen. & open & after (A),(B)\\\hline
1 & 358 & 147 & 185\,704 & 166\,516 & 19\,184 & 2 & 2 & (by hand)\\
2 & 1\,409 & 663 & 481\,504 & 441\,150 & 40\,342 & 0 & 12 & 0\\
3 & 4\,643 & 2\,373 & 1\,025\,544 & 940\,901 & 84\,620 & 8 & 15 & 1\\
4 & 14\,167 & 7\,754 & 2\,191\,516 & 2\,007\,238 & 184\,216 & 18 & 44 & 3\\
5 & 40\,458 & 23\,330 & 4\,259\,804 & 3\,894\,297 & 365\,464 & 10 & 33 & 3\\
6 & 110\,934 & 66\,838 & 8\,251\,146 & 7\,518\,879 & 732\,159 & 27 & 81 & 17\\
7 & 293\,542 & 183\,406 & 15\,275\,162 & 13\,916\,410 & 1\,358\,610 & 25 & 117 & 39\\
8 & 757\,018 & 488\,030 & 28\,246\,352 & 25\,719\,753 & 2\,526\,276 & 60 & 263 & 106\\
\end{tabular}
\medskip
\caption{The angle run. Types are representatives up to symmetry, after the fitting filters. For every
$k$ the exact checker reports every certificate valid. Filters (A)/(B) kill $6/6$, $6/8$, $14/27$,
$12/18$, $20/44$, $28/50$, $48/109$ matchings for $k=2,\dots,8$, all re-checked exactly.}\label{tab:run}
\end{table}

\begin{theorem}\label{thm:B}
There is no three-piece dissection of $H$ into $S$ into simple polygons with exactly one reflex corner in
total.
\end{theorem}

\begin{proof}
The angle run leaves one pair of types. $H$: type I; the chord from $V_1$ to $V_3$ has one bend $r$, the
chord from $V_0$ to a point $P$ inside $E_3$ is straight; the pieces are $A=V_1V_2V_3r$, $C=PV_4V_5V_0$ and
the pentagon $B=V_3PV_0V_1r$, reflex at $r$. $S$: type Iv; points $q_0,q_1$ on $E_0$ (in this order) and $p$
on $E_2$, the chord $q_1p$ with one bend $r'$, the chord $pq_0$ straight; the pieces are the pentagon
$(q_1,W_1,W_2,p,r')$, reflex at $r'$, $Q_1=(p,W_3,W_0,q_0)$ with two right angles, and
$Q_2=(q_0,q_1,r',p)$. The pentagons are matched, so $\angle_B(r)$ equals the reflex angle $\rho$ at $r'$. $C$
cannot go to $Q_1$ (angles $120,120,90,90$ sum to $420$), so $A\leftrightarrow Q_1$ and
$C\leftrightarrow Q_2$. In $A\leftrightarrow Q_1$ the corner $V_2$ ($120^\circ$) is not matched with a right
angle, so it goes to $p$ or $q_0$, its neighbours go to one right angle and to the other of $p,q_0$, and the
opposite corner $r$ goes to the other right angle: $\angle_A(r)=90$. So $\rho=270$ and the angle of $Q_2$ at
$r'$ is $90$. In $C\leftrightarrow Q_2$ the corner matched with $r'$ has angle $90$, so it is $P$ or $V_0$.
Both are impossible as in Pair~2 above.
\end{proof}

For $k=2$ every open matching is killed by (A) or (B). For $k\ge3$ the survivors of (A), (B) are treated in
Section~\ref{sec:main}.

\section{Three arguments valid for every \texorpdfstring{$k$}{k}}\label{sec:general}

\subsection{Some angle must be irrational}

For a subfield $\mathbb K\subset\R$, a direction $(\cos\theta,\sin\theta)$ is \emph{$\mathbb K$-rational}
if $\cos\theta,\sin\theta\in\mathbb K$, and an isometry $x\mapsto Mx+c$ is \emph{$\mathbb K$-linear} if the
entries of $M$ lie in $\mathbb K$.

\begin{theorem}\label{thm:psi}
Let $(P_i,g_i)$ be a dissection of $H$ into $S$ with any finite number of pieces (compact, closure of the
interior, boundary a finite union of segments; no connectivity assumed). Let $\mathbb K\subset\R$ be a
subfield such that every boundary segment of every piece has a $\mathbb K$-rational direction in $H$ and
every $g_i$ is $\mathbb K$-linear. Then $a\in\mathbb K$.
\end{theorem}

\begin{proof}
By Lemma~\ref{lem:P} each piece is a union of finitely many convex polygons (cells) with disjoint
interiors, whose sides lie on lines through boundary segments of the piece; so all sides of all cells have
$\mathbb K$-rational directions in $H$, and, since $M_i$ has entries in $\mathbb K$, also in $S$. The cells
form a dissection of $H$ into convex polygons, and their images a dissection of $S$.

Suppose $a\notin\mathbb K$. Let $V\subset\R$ be the $\mathbb K$-span of $1$, $a$, all coordinates of all
corners of all cells in both placements and of the translation parts $c_i$. It is finite-dimensional and
$1,a$ are $\mathbb K$-independent; choose a $\mathbb K$-linear map $\psi\colon V\to\mathbb K$ with
$\psi(1)=0$, $\psi(a)=1$, and apply it to both coordinates of points.
\begin{enumerate}[label=(\alph*)]
\item $\psi(Mx+c)=M\psi(x)+\psi(c)$, since $M$ has entries in $\mathbb K$.
\item If $w=u+\lambda d$ and $v=u+\mu d$ with $d\in\mathbb K^2$ and $u,v,w$ with coordinates in $V$, then
  $\lambda,\mu\in V$ and $\psi w=\psi u+\psi(\lambda)d$, $\psi v=\psi u+\psi(\mu)d$: $\psi$ keeps
  collinearity along $\mathbb K$-rational lines.
\item For a convex polygon $C$ with corners $c_1,\dots,c_n$ counter-clockwise put
  $2A_\psi(C)=\sum_j\psi(c_j)\times\psi(c_{j+1})$. By (b), inserting a point of a side does not change the
  sum. For $g(x)=Mx+c$ the sum for $g(C)$ is $\det M\cdot2A_\psi(C)$ plus a translation term that vanishes
  because the cycle is closed; if $\det M=-1$ the counter-clockwise order is reversed, which gives another
  factor $-1$. So $A_\psi(g(C))=A_\psi(C)$.
\item In a placement $K'\in\{H,S\}$ let $N$ be the set of all corners of cells and of $K'$, and cut every side
  at the points of $N$ on it into elementary segments. Near an interior point of an elementary segment there
  is no other boundary (two sides of cells cannot cross at a point outside $N$: two half-discs bounded by
  non-parallel lines overlap), so as formal sums of oriented elementary segments $\sum_C\partial C=\partial
  K'$. By (b) each shoelace sum is the sum of $\psi u\times\psi v$ over its elementary segments, so
  $A_\psi(K')=\sum_CA_\psi(C\text{ in }K')$.
\item Here $H$ is in the position fixed in Section~\ref{sec:setting}. The sides of $H$ are unions of
  boundary segments of pieces, so their directions are $\mathbb K$-rational and $\sqrt3\in\mathbb K$; hence $\psi(V_k)=(\cos60k^\circ,\sin60k^\circ)$ and
  $A_\psi(H)=3\sqrt3/2$. The corners of $S$ have coordinates $0,1$, so $A_\psi(S)=0$.
\end{enumerate}
By (c) and (d), $3\sqrt3/2=A_\psi(H)=\sum_CA_\psi(C)=\sum_CA_\psi(g(C))=A_\psi(S)=0$.
\end{proof}

The device (a linear map over a subfield applied to the coordinates, then a signed area) is a standard one
in tiling and dissection problems.

\begin{corollary}\label{cor:psi1}
In a dissection of $H$ into $S$ into any number of simple polygons, not all corner angles are rational
numbers of degrees.
\end{corollary}

\begin{proof}
Suppose all are. Going round a piece, the direction turns by $180-x_c$ at each corner, so if one side of a
piece has a rational direction (in degrees), all have. Some piece has a side on $\partial H$; a piece that
shares, in $H$, a segment of positive length with a rational piece is rational; and every piece is reached,
since otherwise two non-empty unions of pieces would meet in a finite set, which does not disconnect $H$.
Each motion turns all directions of its piece by one angle $\rho_i$, or reflects them,
$\theta\mapsto2\varphi_i-\theta$. A piece with a segment on $\partial S$ has a rational direction there in
$S$, so $\rho_i$ (or $2\varphi_i$) is rational; a piece that shares, in $S$, a segment of positive length with
such a piece has a rational direction there too; and every piece is reached by the same argument in $S$. Let $\mathbb K$ be the real field generated by the cosines and sines of all
these angles: a subfield of a cyclotomic field, so $\mathbb K/\Q$ is abelian. All directions are
$\mathbb K$-rational and all motions $\mathbb K$-linear, so $a\in\mathbb K$ by Theorem~\ref{thm:psi}. But
$(3a)^4=12$ and $x^4-12$ is irreducible over $\Q$ (Eisenstein at $3$), so $\Q(a)$ has degree $4$ and is not
normal (it is real, while the root $i\,12^{1/4}/3$ is not), whereas every subfield of an abelian extension
of $\Q$ is normal.
\end{proof}

\begin{corollary}\label{cor:psi2}
A matching whose angle system, with closed bounds and the chord bounds of (A), fixes every corner angle of
the three pieces (in the sense of filter (C)) has no realisation.
\end{corollary}

\begin{proof}
The certified bounds are rational, so every angle of a realisation would be a rational number of degrees.
\end{proof}

\subsection{Corner chains}

Fix a three-piece dissection of $H$ into $S$ into simple polygons. A \emph{corner} is a corner of a piece; in
each split it sits at a node, and its two \emph{neighbours} are the nodes at the other ends of its two sides
(the neighbouring corners of the same piece). Isometries keep the angle of a corner and the lengths of its
two sides.

\emph{Bend step.} Let a corner $c$ of a piece $X$ sit, in the split of $K\in\{H,S\}$, at a bend $p$. By
Lemma~\ref{lem:cut} exactly one other piece $Y$ is at $p$, with a corner $c'$, and the two angles sum to
$360$. If $c$ and $c'$ have the same two neighbours $u,v$ in $K$, write $c\rightsquigarrow_Kc'$. Then the
sides of $c'$ are the same segments $[p,u]$, $[p,v]$ as those of $c$, so $c'$ has angle $360-\angle c$ and
the same two side lengths. (The condition is needed: if $Y$ passes straight through $u$, its side runs past
$u$ and is longer.)

\emph{Corner chain.} A corner chain from a corner $c_0$ is a sequence
$c_0\rightsquigarrow_Hc_1\rightsquigarrow_Sc_2\rightsquigarrow_H\cdots\rightsquigarrow_Sc_{2m}$ ($m\ge0$)
such that $c_{2m}$, in $H$, sits at an uncut corner $V_i$ of $H$ whose neighbours are $V_{i-1}$ and
$V_{i+1}$ (no attachment inside $E_{i-1}$, $E_i$). Then $c_0$ has angle $120^\circ$ and two sides of length
$a$: this holds for $c_{2m}$, and each of the $2m$ steps replaces the angle $\theta$ by $360-\theta$ and keeps
the side lengths.

\begin{lemma}\label{lem:E3}
In a three-piece dissection of $H$ into $S$ into simple polygons, there is no point $x$ of $S$ at which two
corners of two different pieces both have corner chains.
\end{lemma}

\begin{proof}
Both corners have angle $120^\circ$, and $240>180$, so $x$ is an interior point of $S$. A simple polygon
reaches $x$ with one sector, so the two given sectors are different and the remaining $120^\circ$ belong to
the third piece. If the two given sectors were not adjacent, the remainder would be two sectors, both of the
third piece, which a simple polygon does not have; so the remaining $120^\circ$ form one sector. The three
sectors are bounded by three rays at mutual $120^\circ$, and each ray bounds one of the two given corners,
so it carries a side of length $a$ starting at $x$, inside $S$. This contradicts Lemma~\ref{lem:E}.
\end{proof}

The case $m=0$ for both corners says: two uncut corners $V_i,V_j$ of $H$ in different pieces, with no
attachment inside $E_{i-1},E_i,E_{j-1},E_j$, never go to the same point of $S$. Lemma~\ref{lem:E3} needs
three pieces and simple polygons (with more pieces, or a piece with several sectors at $x$, the remaining
$120^\circ$ need not be one sector). Whether its hypothesis holds is decided matching by matching.

\subsection{Lengths of glued segments}

Fix a matching and suppose that a dissection into three simple polygons realises it. In each split call the
nodes of Section~\ref{sec:cut} \emph{nodes}. We use four facts.
\begin{enumerate}[label=(F\arabic*)]
\item A side of a piece is a segment between two consecutive corners of the piece; a node lies in its
  relative interior only if it is a T-junction at which this piece passes straight. (At a bend every piece
  present has a corner by definition; at a corner of $K$, at an attachment and at a Y- or R-junction by the
  argument for the bounds (4) in Section~\ref{ssec:angle}.)
\item Different nodes are different points, so a segment between two nodes has positive length.
\item A segment is determined by its two end points, so two sides, or parts of sides, in one split with the
  same two end nodes are the same segment.
\item A side of an $H$-piece and the side of its $S$-piece between the images of its two end corners have the
  same length.
\end{enumerate}
Introduce an unknown $\ell(s)>0$ for every side $s$ of a piece (its length, the same in $H$ and in $S$ by
(F4)) and, in each split, an unknown $e(u,v)>0$ for every pair of consecutive nodes $u,v$ on a side of a
piece (an \emph{elementary segment}, named by its end nodes, (F3)). For every side and each split write the
equation $\ell(s)=\sum e(u,v)$ over the elementary segments of $s$ in that split (F1). This is a homogeneous
linear system $Ax=0$, and a realisation gives a solution with all coordinates positive (F2).

\begin{lemma}\label{lem:LT}
If there is a rational vector $y$ with $c=y^{\top}A\ge0$ componentwise and $c\ne0$, the matching has no
realisation.
\end{lemma}

\begin{proof}
For the positive solution $x$ of a realisation, $0=y^{\top}Ax=c\cdot x>0$.
\end{proof}

The lemma uses no angle, no direction and no value of $a$ or $1$. Its rows with three terms are exactly the
sides passing straight through a T-junction: $|\text{bar}|=|\text{part}|+|\text{part}'|$. The smallest
contradiction it can find is the following.

\begin{lemma}\label{lem:X}
Let a corner $c$ of a piece $X$ and a corner $c'$ of a piece $Y$ sit at one bend $b$ of the $H$-split and,
through the matching, at one bend $b'$ of the $S$-split. At $b$ let $X$ have sides $p_1,p_2$ and $Y$ sides
$q_1,q_2$, with $p_i$ and $q_i$ leaving $b$ along the same ray. Two sides leaving a bend along one ray share
their first elementary segment, and the longer one passes straight through the first node; so each pair has
a comparison $=$, $<$ or $>$ read off the node lists. Suppose that at $b'$ the pairs are swapped: $p_1$ runs
with $q_2$ and $p_2$ with $q_1$. If the four differences around the cycle $p_1\sim_Hq_1\sim_Sp_2\sim_Hq_2
\sim_Sp_1$, which add up to $0$, are not all zero and all non-zero ones have the same sign, there is no
realisation. (If the pairs are kept, a pair compared differently in $H$ and in $S$ gives a contradiction.)
\end{lemma}

\begin{proof}
The lengths are the same in both splits, the sum telescopes to $0$, and a sum of terms of one sign, not all
zero, is not zero.
\end{proof}

Lemma~\ref{lem:X} is a special case of Lemma~\ref{lem:LT}. A swapped double bend alone gives no
contradiction: in real dissections where a piece is reflected in its own axis of symmetry, swapped double
bends occur with comparisons of mixed signs.

\section{Proof of the Main Theorem (i)}\label{sec:main}

By Corollary~\ref{cor:k} and Section~\ref{sec:types}, every dissection of $H$ into $S$ into three simple
polygons with $k$ reflex corners realises a matching of two representative types with $k$ reflex corners.
For $k=0$ and $k=1$ every matching is excluded by Theorems~\ref{thm:A} and~\ref{thm:B}, and for $k=2$ by the
angle run and filters (A), (B). For $k=3,\dots,8$, the angle run and filters (A), (B) leave the $169$
matchings of Table~\ref{tab:final}, and each of them is excluded twice:
\begin{itemize}
\item by filter (C), with exact certificates (C:eq or E:star), every one re-checked; and
\item without filter (C): by Corollary~\ref{cor:psi2} if every angle is fixed, otherwise by
  Lemma~\ref{lem:E3} (all seven such matchings are stars), otherwise by Lemma~\ref{lem:LT}.
\end{itemize}
The second of these exclusions is also checked in Lean~4, under the assumptions stated in
Section~\ref{sec:lean}. This proves (i). \qed

\begin{table}[ht]
\small
\begin{tabular}{r r r r r r}
 & survivors & filter (C): & all angles fixed & corner chains & lengths\\
$k$ & of (A), (B) & C:eq / E:star & (Cor.~\ref{cor:psi2}) & (Lem.~\ref{lem:E3}) & (Lem.~\ref{lem:LT})\\\hline
3 & 1 & 0 / 1 & 0 & 1 & 0\\
4 & 3 & 2 / 1 & 2 & 1 & 0\\
5 & 3 & 3 / 0 & 3 & 0 & 0\\
6 & 17 & 16 / 1 & 15 & 1 & 1\\
7 & 39 & 37 / 2 & 29 & 2 & 8\\
8 & 106 & 104 / 2 & 53 & 2 & 51\\\hline
total & 169 & 162 / 7 & 102 & 7 & 60\\
\end{tabular}
\medskip
\caption{The survivors of the angle run and filters (A), (B), and the two independent ways in which each is
excluded. In the last three columns each matching is counted once, in the first column that applies. In all,
Lemma~\ref{lem:LT} excludes $112$ of the $169$; the $60$ of the last column are all the survivors that have a
free angle and no point of $S$ at which two corners of two different pieces both have corner
chains.}\label{tab:final}
\end{table}

\begin{remark}
The seven matchings excluded by Lemma~\ref{lem:E3} are exactly the seven E:star matchings of filter (C).
In each of them the $H$-split is a tripod from a T-junction to $V_0,V_2,V_4$ and the $S$-split a tripod from a
Y-junction $z'$ to $W_0$, $W_1$ and a point of $E_2$, with a number of bends that grows with $k$; all three
corners at $z'$ have corner chains, of $0$, $2$ or $4$ steps. Four of the seven already fall to the case
$m=0$. In the $60$ matchings of the last column the free corners lie on cycles of bends (double bends and
longer cycles); $38$ of them fall to Lemma~\ref{lem:X} alone, the other $22$ (all at $k=8$) need longer
chains of equal lengths. In every matching killed by Lemma~\ref{lem:LT}, a class of equal lengths contains a
bar and one of its own parts, except one at $k=6$, which uses two T-relations.
\end{remark}

We give some of the matchings by hand. Pieces of the $H$-split are $H_0,H_1,H_2$ and of the $S$-split
$S_0,S_1,S_2$; $X\mapsto Y$ means that the corner $X$ is aligned with the corner $Y$.

\emph{The star ($k=3$).} $H$: tripod with junction $z$ and legs to $V_0,V_2,V_4$, the legs to $V_0,V_4$
straight, the leg to $V_2$ with three bends, the piece containing $V_1$ straight at $z$. $S$: tripod with
Y-junction $z'$ and legs to $W_0$, $W_1$ and $Q\in E_2$, the legs to $W_0$ and $Q$ straight and the leg to
$W_1$ with three bends (so each split has $k=3$ bends). In the surviving alignment the uncut corners $V_1$
and $V_5$ of two different pieces both go to $z'$. No side of $H$ has an attachment inside, so
Lemma~\ref{lem:E3} with $m=0$ applies. (Directly: $|z'W_0|=|z'Q|=a$ and $|z'b|=a$ for the first bend $b$ of
the bent leg, and the three legs at $z'$ are at mutual $120^\circ$, which Lemma~\ref{lem:E} forbids.) The
same family recurs at $k=4,6,7,8$.

\emph{A side of length $2a$ ($k=4$).} $H$: tripod with ends $V_0$, $V_1$ and $P\in E_3$, one bend on each
leg, R-junction; $S$: two chords sharing the point $Q\in E_2$ (type Iv). The piece $H_0=(V_0,V_1,b_1,z,b_0)$
goes, reversed, to $S_0=(p_0,W_1,W_2,Q,\beta)$ with $V_0\mapsto Q$, $V_1\mapsto W_2$; since $V_0V_1=E_0$,
$|QW_2|=a$. The piece $H_2=(P,V_4,V_5,V_0,b_0,z,b_2)$ goes to $S_1=(Q,W_3,W_0,p_2,\dots)$ with $V_5\mapsto
Q$, $V_0\mapsto W_3$, so $|QW_3|=a$. As $Q$ lies inside $E_2$, $1=|W_2Q|+|QW_3|=2a$; but $(2a)^2=8\sqrt3/9\ne1$.

\emph{A double bend ($k=8$).} Two of the matchings at $k=8$ in the last column of Table~\ref{tab:final} are
the following. Like all matchings of that column, they have a free angle and no point of $S$ at which two
corners of two different pieces both have corner chains, so neither Corollary~\ref{cor:psi2} nor
Lemma~\ref{lem:E3} applies. $H$: type D with ends in $E_0$ and $E_3$, a T-junction $y_1$ at which the enclosed piece $H_2$
passes straight, an R-junction $y_2$, four bends $r_0,\dots,r_3$ on the edge between $H_1$ and $H_2$, one bend
$R_0$ on the edge between $H_0$ and $H_2$, and one bend on each leg. $S$: type D with a Y-junction $y_1'$, a
T-junction $y_2'$ ($S_0$ straight), four bends $r_0',\dots,r_3'$ on the edge between $S_0$ and $S_2$ and four
on a leg. The matching sends $H_1$ to $S_0$ (reversed) and $H_2$ to $S_2$, and the corners of $H_1$ and of $H_2$
at $r_0$ both go to $r_0'$: a double bend. At $r_0$, $H_1$ has the sides $p_1=[r_0,y_1]$ and $p_2=[r_0,r_1]$,
and $H_2$ has $q_2=[r_0,r_1]$ and its side $q_1$ from $r_0$ straight through $y_1$ to $R_0$; so
$|p_1|<|q_1|$ and $|p_2|=|q_2|$. In $S$ the pairs are swapped: $p_1$ and $q_2$ are both the segment
$[r_0',y_1']$, and $p_2$ and $q_1$ are both the segment $[r_0',r_1']$. Hence
$|q_1|=|p_2|=|q_2|=|p_1|<|q_1|$, a contradiction (Lemma~\ref{lem:X}). The second matching differs only in
which piece is reflex at the bends, which lengths do not see. Both are also killed by C:eq certificates.

\section{Pieces with connected interior}\label{sec:H}

\begin{proposition}\label{prop:H}
Assume the main theorem of \cite{K}. Let the pieces $P,Q,R$ with the isometries $g_P,g_Q,g_R$ form a
three-piece dissection of $H$ into $S$ as in Section~\ref{sec:setting}, and suppose that $\interior P$, $\interior Q$ and $\interior R$ are
connected. Then $P$, $Q$ and $R$ are simple polygons.
\end{proposition}

A \emph{hole} of a piece $X$ is a bounded component of $\R^2\setminus X$; a \emph{pinch} of $X$ is a boundary
point at which the germ of $X$ has two or more sectors.

\begin{proof}
(a) \emph{A hole lies in $H$ and its closure is a union of whole pieces.} Let $O$ be a hole of $P$; it is open.
$\R^2\setminus H$ is connected, unbounded and disjoint from $P$, so $O\subset H$. For $X\in\{Q,R\}$,
$\interior X\cap P=\emptyset$, and $\interior X$ is connected, so either $\interior X\subset O$ or
$\interior X\cap O=\emptyset$. So $\cl(O)$ is the union of the pieces whose interior lies in $O$: every $x\in O$ lies in some piece $X\ne P$, and since
$x\in X=\cl(\interior X)$ and $O$ is an open neighbourhood of $x$, $O$ meets $\interior X$, so
$\interior X\subset O$. The same holds in $S$ for the images.

(b) \emph{A piece with connected interior and no hole is a simple polygon.} Suppose $P$ has no hole and a
pinch $x$. Around $x$ the sectors of $P$ and of the complement alternate, and there are at least two of each.
Take two sectors $W_1,W_2$ of $P$ consecutive among those of $P$, with a complementary sector $C_1$ between
them on one side and another, $C_2$, on the other. Join points $w_i\in\interior W_i$ by a simple polygonal arc
$\alpha\subset\interior P$, let $a_i$ be the point of $\alpha\cap[x,w_i]$ closest to $x$, and let $\gamma$ be
the simple closed polygon $[x,a_1]\cup\alpha|_{a_1\to a_2}\cup[a_2,x]\subset P$. Near $x$, $C_1$ and $C_2$ lie
on different sides of $\gamma$, so one of them meets the bounded side; the component of $\R^2\setminus P$
containing it is disjoint from $\gamma$ and hence bounded: a hole. So every boundary point of $P$ has one
sector, $\partial P$ is a disjoint union of simple closed polygons $J_1,\dots,J_m$, and
$\R^2\setminus\bigcup J_i$ has $m+1$ components, each in $\interior P$ or in $\R^2\setminus P$. Both of
these sets are connected, so $m=1$, and $P$ is the closed disk bounded by $J_1$.

(c) \emph{A hole gives a two-piece dissection.} Suppose $P$ has a hole, and let $\hat P$ be $P$ together with
its holes; $\hat P$ is compact, the closure of its interior, with polygonal boundary. Let $T_1$ be the set of
pieces whose interior lies in a hole of $P$ (non-empty by (a)), and $T_2$ the set of pieces whose image fills
a hole of $g_P(P)$ in $S$; $\operatorname{area}(\bigcup T_2)=\operatorname{area}(\bigcup T_1)$. If
$T_1=\{Q,R\}$, then $\hat P=H$ and $g_P(H)\subset S$ has the area of $S$, so $H\cong S$, which is false. If
$T_1=\{Q\}$, then by area $T_2=\{Q\}$ or $T_2=\{R\}$. If $T_2=\{Q\}$, then $(\hat P,R)$ with $(g_P,g_R)$ is a
two-piece dissection of $H$ into $S$. If $T_2=\{R\}$, then $g_P(Q)=g_R(R)$, so $R\cong Q$, and $(\hat P,R)$
with $(g_P,\,g_Q\circ g_P^{-1}\circ g_R)$ is a two-piece dissection of $H$ into $S$. The case $T_1=\{R\}$ is
the same. A square is a rectangle, so \cite{K} excludes all of these. Hence no piece has a hole, and by (b)
every piece is a simple polygon.
\end{proof}

The theorem of \cite{K} is formalized in Lean~4 for pieces that are finite unions of convex polygons; by
Lemma~\ref{lem:P}, the pieces $\hat P$ and $R$ above are of this kind. Proposition~\ref{prop:H} and (i) give
(ii) of the Main Theorem. \qed

Proposition~\ref{prop:H} does not apply when the interior of a piece is disconnected: a bow-tie piece can have
one part inside a hole of another piece and one part outside, touching at a pinch, and then the closure of the
hole is not a union of whole pieces. For such pieces Lemma~\ref{lem:cut} and the angle system do not apply
either, since one piece is several faces of the cut graph.

\section{The computer verification}\label{sec:verify}

All programs are in Python and use only the standard library, except that floating-point LPs (SciPy's
HiGHS) propose certificates. The checkers are run with \texttt{python3 -S}, so that no numerical library can be
imported, and they use exact rational arithmetic (\texttt{fractions}). The programs and their outputs (the
logs and the records of the open matchings and of the filters) are available at \codeurl. The certificate
files of the angle run are not included there (at $k=8$ alone they take $2.9$ GB); they are regenerated by
running the angle run for the given $k$, and the exact checker verifies whatever certificate files it is
given, in the same way as the original ones.

\subsection*{The pipeline}
\begingroup\raggedright
\begin{itemize}
\item The convex case (Theorem~\ref{thm:A}): an enumeration, a program that proposes certificates, and an
  exact checker.
\item One reflex corner (Theorem~\ref{thm:B}): the same three, written for this case.
\item Every $k$: the enumeration of the types, the angle run, and the exact checker; for $k\ge6$ the same code
  run in parallel and, at $k=8$, split by signature into $256$ buckets to bound the memory (what is computed
  is unchanged; the split enumeration was compared position by position with the sequential one at $k=3,4$,
  with $16$ buckets).
\item Filters (A), (B) and their exact checker.
\item Filter (C) and its exact checker, and a program that counts the fixed angles from the checked
  certificates (Corollary~\ref{cor:psi2}).
\item The test of Lemma~\ref{lem:E3}, and the tests of Lemmas~\ref{lem:LT} and~\ref{lem:X}, with an exact
  phase-1 simplex (Bland's rule). When the system has no positive solution the program returns $y$ and
  re-checks $y^{\top}A\ge0$, $\ne0$ exactly; otherwise it returns a positive solution and checks $Ax=0$
  exactly, so a faulty simplex can stop the run but cannot produce a wrong verdict.
\end{itemize}
\endgroup
The file names are listed in the \texttt{README.md} of the repository, and its \texttt{numbers.md} names, for every
number in this paper, the program and the saved output that give it.
At $k=8$ the angle run, its exact check and the filters took about five and a half hours on three processes,
including two separate enumerations of the types (about $17$ GB each); the certificate files of the angle run
take $2.9$ GB.

\subsection*{What the checks cover}
The exact checkers re-enumerate the types and the matchings themselves, check that the stored records are
exactly the matchings in order and that every file is complete, and check every certificate in rational
arithmetic. They are independent of the LP, but not of the type generator: they use the same enumeration code.
At $k=8$ the checker read a second enumeration made by a separate run, which agreed with the first type by
type; the list of open matchings is the set of records marked open in the certificate files. The checker of
filter (C) uses the same routine that sets up the equations as the filter, so it certifies the elimination,
not the equations.

\subsection*{Independent checks}
The following were done by the review passes, with programs written separately.
\begin{itemize}
\item \emph{Types and matchings.} An independent enumeration, which does not type in the six topologies but
  derives them by trying all combinations of edge ends and keeping the plane graphs with three simple inner
  faces, and an independent matching program with its own angle equations (floating-point LP, so a count,
  not a proof). For every $k=1,\dots,8$ it gives the same representative types, split by topology, with no
  type in only one of the two lists, the same numbers of matchings and of open matchings, and the same set of
  open pairs of types (for $k\ge4$ also the same numbers of clashes, infeasible and degenerate matchings as in
  Table~\ref{tab:run}). At $k=0$ it leaves $16$ matchings on the three pairs of Theorem~\ref{thm:A}. At $k=8$
  it was run without the bucket split.
\item \emph{More for small $k$.} For $k=0$ an independent enumeration by cutting real coordinates realised
  only listed types (the unrealised ones are non-geometric); for $k=1$ random real cut graphs ($6$ million
  instances in $H$, $1.8$ million in $S$) and for $k=2,3$ random real cuts ($12$ million tries per case) gave
  no type missing from the list; for $k\le3$ runs without symmetry reduction left exactly the images of the
  reduced survivors.
\item \emph{The exact checks} were re-run with numerical libraries blocked, with the same results: all checks
  at $k=0,1,2,3,7,8$, the checks of the filters at $k=6$, the checks of filters (A), (B) at $k=2,\dots,5$
  and of filter (C) at $k=3,4,5$.
\item \emph{Filter (C).} The equations were set up a second time by independent floating-point code at
  $k=4,5,6,8$: the C:eq matchings are inconsistent and the E:star matchings consistent, as in (C).
\item \emph{Corner chains.} The chain-following of Lemma~\ref{lem:E3} was implemented twice in the main code
  (from the type data and from the printed listings) and once from the statement by a review pass, which
  decides the kind of a node from the angles at it rather than from its label; all agree on all $169$
  matchings. All three read the same type data.
\item \emph{Lemma~\ref{lem:LT}.} A review pass implemented Lemmas~\ref{lem:LT} and~\ref{lem:X} from their
  statements without importing any of the main code and without a simplex, and obtained the same verdict
  on all $169$ matchings and on all $553$ matchings left by the angle run for $k=3,\dots,8$. No side of a
  piece passes through two T-junctions in any of these types (the program would skip such a row, which only
  weakens it). As positive controls, real three-piece dissections (of a square into itself with pieces
  reflected in their axes of symmetry, which have bends, T-junctions on chains of equal lengths and swapped
  double bends; of a $9\times4$ rectangle into a $6\times6$ square; and of $H$ into a rectangle) were typed from
  exact coordinates: none is killed, and their true lengths satisfy every row exactly. Of two artificial wrong
  correspondences, the one whose lengths are inconsistent is killed.
\end{itemize}

\subsection*{What was not done}
The exact check of the angle run at $k=4,5,6$ was run once and not repeated. For $k\ge4$ there are no runs without symmetry reduction and no sampling of real cuts. The certificates of
Lemma~\ref{lem:LT} are recomputed and verified by the program, not stored for a separate checker. The
independent enumeration was written once (for $k\le3$) and re-run unchanged for larger $k$; it is
independent of the main code but there is no third enumeration. Apart from the last step and
the statements that Lean proves on the way to it (Section~\ref{sec:lean}), nothing in this paper has been
formally verified: not the enumeration and its
certificates, not filters (A)--(C), Theorems~\ref{thm:A} and~\ref{thm:B}, Lemma~\ref{lem:cut},
Corollary~\ref{cor:psi1} or Proposition~\ref{prop:H}, and not the passage from a dissection to the matching
it realises.

\section{The Lean formalization of the last step}\label{sec:lean}

The last step of the proof of (i), the exclusion of the $169$ survivors without filter (C)
(Section~\ref{sec:main}), is formalized in Lean~4 (Lean v4.37.0-rc1 with Mathlib). The code is in the
directory \texttt{lean/} of \codeurl. It has about $2\,100$ lines written by hand and about $6\,300$ lines
of data, which the included program \texttt{gen/mk.py} writes from the stored records of the $169$
matchings. The main theorem, in \texttt{Paper2/Main.lean}, is
\begin{center}
\texttt{theorem Paper2.no\_realisation :}\\
\texttt{$\forall$ p $\in$ survivors, Realisation p.1 $\to$ False}
\end{center}
where \texttt{survivors} is the list of the $169$ matchings, each with a certificate, and
\texttt{Realisation m} is described below. \texttt{\#print axioms} reports that it depends only on the
standard axioms \texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}. The code contains no
\texttt{sorry}, no \texttt{native\_decide} and no declared axiom.

\subsection*{What Lean proves}
\begin{itemize}
\item For each of the $169$ matchings, a check of its certificate evaluates to \emph{true} in the Lean kernel
  (\texttt{decide +kernel}). The angle equations and the length equations that the certificates refer to are
  set up inside Lean from the type data. The counts are checked as well: $169$ matchings, of which $102$ carry
  a certificate for Corollary~\ref{cor:psi2}, $7$ for Lemma~\ref{lem:E3} and $60$ for Lemma~\ref{lem:LT},
  the split of Table~\ref{tab:final}. (The certificates were computed again for Lean, by an LP and an exact
  check in Python; only the kernel check is relied on.)
\item A passed check excludes a realisation (\texttt{check\_sound}):
  \begin{itemize}
  \item \emph{Corollary~\ref{cor:psi2}.} The certificate bounds every corner angle from above and from below
    by the same multiple of $15^\circ$, using only the node sums, the piece sums and the closed bounds, so
    for these $102$ matchings neither the turning condition (3) nor the chord bounds of (A) are needed. The
    field of \texttt{Realisation} for this case (below) then gives a $\Q(\sqrt2,\sqrt3)$-rational cell
    dissection, which Theorem~\ref{thm:psi} and $a\notin\Q(\sqrt2,\sqrt3)$ exclude. Because every fixed angle
    is a multiple of $15^\circ$, the field $\Q(\sqrt2,\sqrt3)$ replaces the Galois argument of
    Corollary~\ref{cor:psi1}.
  \item \emph{Lemma~\ref{lem:E3}.} The check follows the two corner chains through the type data (bend steps,
    and an uncut corner of $H$ with uncut neighbouring sides at the end), and reads off the type of the
    $S$-split that the two corners at the junction share a ray, in place of the argument with sectors in the
    proof of Lemma~\ref{lem:E3}. Lean derives that both corners have angle $120^\circ$ and sides of length
    $a$, and Lemma~\ref{lem:E} gives the contradiction.
  \item \emph{Lemma~\ref{lem:LT}.} The check verifies $y^{\top}A\ge0$, $y^{\top}A\ne0$ exactly, and Lean
    proves that all unknowns of a realisation are positive.
  \end{itemize}
\item On the way, Lean proves Theorem~\ref{thm:psi} in the abstract form described in (2) below,
  $a\notin\Q(\sqrt2,\sqrt3)$ and Lemma~\ref{lem:E}; it also proves Lemmas~\ref{lem:fitH}
  and~\ref{lem:fitS}, which the main theorem does not use.
\end{itemize}

\subsection*{What is assumed}
Two things are assumed rather than proved in Lean.
\begin{enumerate}[label=(\arabic*)]
\item \emph{The list.} Lean shows that none of these $169$ matchings is realised, not that they are all the
  matchings that are left. The enumeration of the types and of the matchings, the angle run and filters (A),
  (B) are not formalized, nor are the cases $k\le2$; the $169$ matchings enter Lean as data written by
  \texttt{gen/mk.py}.
\item \emph{The realisation.} \texttt{Realisation m} is a structure whose fields are the facts that the paper
  derives for a dissection into three simple polygons that realises \texttt{m}:
  \begin{itemize}
  \item the angle system: piece sums, node sums in both splits (with $120$, $90$, $180$, $360$ and the
    T-junctions as in (1) of Section~\ref{ssec:angle}) and the closed bounds;
  \item positions of the nodes of both splits, with the nodes at corners of $H$ at those corners, the nodes of
    the $S$-split in $S$, and different nodes at different points (F2);
  \item (F1): a side of a piece is the segment through the nodes at which it passes straight, so its length is
    the sum of the lengths of its elementary segments;
  \item isometries $g_i$ that map each corner of an $H$-piece to the aligned corner in $S$ (this gives (F4));
  \item the angle of a corner in $S$ is the counter-clockwise angle from the ray to one neighbouring corner to
    the ray to the other;
  \item if all corner angles are multiples of $15^\circ$, a $\Q(\sqrt2,\sqrt3)$-rational cell dissection of
    $H$ into $S$ in the form of the hypothesis of the Lean version of Theorem~\ref{thm:psi}: finitely many
    cells, given by their corners, with $\Q(\sqrt2,\sqrt3)$-linear motions, such that for every function $f$
    of two points that is antisymmetric and additive along $\Q(\sqrt2,\sqrt3)$-rational lines, the sums of
    $f$ around the cells add up to its sum around $\partial H$, and likewise in $S$ (a reflected cell with
    sign $-1$). This packs Lemma~\ref{lem:P}, step (d) of the proof of Theorem~\ref{thm:psi} and the
    propagation of directions in the proof of Corollary~\ref{cor:psi1}; the rest of the proof of
    Theorem~\ref{thm:psi} is proved in Lean.
  \end{itemize}
  That a real dissection has these properties (Lemma~\ref{lem:cut}, the types, and the facts about simple
  polygons that Sections~\ref{sec:cut}--\ref{sec:general} use) is not formalized.
\end{enumerate}
In short, Lean proves that no matching in the list of $169$ has a \texttt{Realisation}. That this excludes
every dissection with $k=3,\dots,8$ reflex corners needs (1) and (2), and these rest on the computation and
the arguments of this paper, not on Lean.

\section{Open questions}\label{sec:open}

\begin{itemize}
\item \emph{More reflex corners.} The pipeline decides each fixed $k$, but each step costs about $2.6$ times as
  many types and $1.85$ times as many matchings; $k=9$ has not been run. Corollary~\ref{cor:psi2},
  Lemma~\ref{lem:E3} and Lemma~\ref{lem:LT} hold for every $k$, but they are tests of one matching at a time,
  and the matchings to be tested are produced by the enumeration at fixed $k$. At $k\le8$ every survivor falls
  to one of them, and in every survivor with a free angle the free corners lie either all on cycles of bends
  (and Lemma~\ref{lem:LT} applies) or all on chains to a star (and Lemma~\ref{lem:E3} applies). This is an
  observation, not a proof. A proof for all $k$ would show that every survivor has one of these forms, and
  replace the enumeration.
\item \emph{Disconnected pieces.} Pieces whose interior is disconnected (bow-ties, two separate parts) are not
  covered. Only Lemmas~\ref{lem:fitH}, \ref{lem:fitS}, \ref{lem:E} and Theorem~\ref{thm:psi} apply to them.
\item \emph{Four pieces}, and hence $s(6)$: the best known bounds for polygonal pieces are $3\le s(6)\le5$
  (\cite{K}, and Busschop's dissection \cite{OEIS}, \cite[Fig.~1]{KKU}, \cite[p.~118]{Fr}). Excluding pieces with few reflex corners would not suffice to prove
  $s(6)\ge4$.
\item \emph{Curved cuts}, which the definition of \cite{ST} allows, are not treated.
\item A \emph{formal verification} of the enumeration and of its certificates, and of the passage from a
  dissection to the matching it realises (the two assumptions of Section~\ref{sec:lean}).
\end{itemize}

\subsection*{Acknowledgments}
This work was carried out with the AI system Claude (Anthropic), which produced the argument, the programs, the
Lean code and most of the text. The author takes full responsibility for the content. The question goes back to
the problem of the least number of pieces surveyed by Sloane and Theobald \cite{ST}.

\end{document}